\documentclass[11pt,a4paper]{article}
\newif\ifzh\zhfalse
\usepackage[margin=23.5mm,top=24mm,bottom=24mm,headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,xcolor,fancyhdr}

\usepackage[unicode,colorlinks=true,urlcolor=teal]{hyperref}
\definecolor{accent}{HTML}{155E67}
\definecolor{ink}{HTML}{152735}
\definecolor{soft}{HTML}{526572}
\newcommand{\topic}[2]{\par\addvspace{6pt}{\large\bfseries\color{accent}#1\quad #2\par}\nopagebreak}
\newcommand{\lead}[1]{{\bfseries\color{accent}#1}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\refpaper}{\href{https://arxiv.org/abs/2611.39908v1}{arXiv:2611.39908v1}, \S 1, p.~1.}
\newcommand{\formula}{
\begin{align*}
 N(t)&=t_1^3+t_2^3+t_3^3+t_1^2t_2+t_1^2t_3+t_2^2t_3+t_1t_2t_3,\\
 A(t)&=t_1^2+t_2^2+t_3^2+t_1t_2+t_1t_3+t_2t_3,\qquad q=\sum_{i=1}^3a_ib_i,\\
 G_1&=N(a)+uw_1w_2,\qquad G_2=N(b)+w_3(q+u^2),\\
 H&=N(a)+a_1a_2b_1+a_2a_3b_2+a_3a_1b_3+w_3 A(a)+N(w)\\
  &\hspace{1.4em}{}+u(u^2+w_1^2+w_2^2+w_3^2+w_1w_3+w_2w_3),\\
 S&=\sum_{i=1}^3a_ib_i(u+a_i+b_i),\qquad F=N(z)+S+2H .
\end{align*}
\[
\boxed{\begin{aligned}
 C_1&=G_1+2N(y_1)+4N(v_1),\\
 C_2&=G_2+2N(y_2)+4N(v_2),\\
 C_3&=F+4N(v_3).
\end{aligned}}
\]}
\newcommand{\parity}{
\[
 N(t)=1+\prod_{i=1}^3(1+t_i)=\delta(t),\qquad
 A(t)=\delta(t)+t_1t_2t_3.
\]}
\newcommand{\low}{
\[
 \alpha=\delta(a)=u w_1 w_2,\qquad
 \beta=\delta(b)=w_3(q+u),\qquad \delta(z)=uq. \tag{1}
\]}
\newcommand{\oddterm}{
\[
 xy(u+x+y)\equiv uxy+x+y
 \equiv u(x+u)(y+u)-u\equiv -u\pmod 4 .
\]}
\newcommand{\carry}{
\[
 H=1+a_1a_2b_1+a_2a_3b_2+a_3a_1b_3+\beta a_1a_2a_3
 \quad(\F_2).\tag{2}
\]}
\newcommand{\contradictiondisplay}{
\[
 C_3\equiv S+2H\equiv m+2(1+m/2)\equiv 2\pmod 4 .
\]}
\newcommand{\refnote}{\par\medskip\hrule\smallskip{\footnotesize\color{soft}
[1]\; R. Dietmann, \emph{Systems of cubic forms over $p$-adic fields}, \refpaper\par}}

\hypersetup{pdftitle={Three cubic forms in 28 variables over Q\unichar{8322} violating the Artin-type bound},pdfauthor={Siyuan Li}}
\begin{document}
\color{ink}
{\fontsize{20.74}{24}\selectfont\bfseries Three cubic forms in 28 variables over $\Q_2$\\ violating the Artin-type bound\par}
\medskip
{\large Siyuan Li\par}
\lead{Abstract.}The Artin-type bound for systems of cubic forms [1] predicts that $r$ such forms over $\Q_p$ in $n>9r$ variables have a nontrivial common zero. We disprove this prediction with three integral cubic forms over $\Q_2$ in $28>9\cdot 3$ variables. Congruences modulo $2$, $4$ and $8$ force every coordinate of a common zero modulo $8$ to be even. Taking direct sums gives counterexamples for every $r\ge 3$ and $9r<n\le 9r+\lfloor r/3\rfloor$.

\topic{1}{The three forms}
Take the variables in the order $(u,w,a,b,z,y_1,y_2,v_1,v_2,v_3)$, where $u$ is a scalar and every other block is a triple. For a triple $t=(t_1,t_2,t_3)$ use the following notation.
\formula
\lead{Theorem.}Every common zero of $C_1,C_2,C_3$ modulo $8$ has all coordinates even. Their only common zero over $\Q_2$ is the origin.

\topic{2}{The first thirteen coordinates}
Choose integer representatives of a common zero modulo $8$. First work in $\F_2$, writing the same letters for the residues. Let $\delta(t)$ indicate that the triple $t$ is nonzero. Expanding the product and using $s^2=s$ in this field gives
\parity
In particular, an even value of $N$ forces the entire triple to be even, in which case its value is divisible by $8$ by homogeneity. Since $S=uq$ in $\F_2$, our equations give
\low
If $q=1$ then both $a$ and $b$ are nonzero. The first equality forces $u=1$, and the second then forces $\beta=0$, a contradiction. Thus $q=0$, $z=0$ and $\beta=u w_3$ in $\F_2$.

\lead{Even $u$.}Equation (1) forces $a,b$ to be even. Thus $S$ and $N(z)$ are divisible by $8$. Reducing $C_3$ modulo $4$ shows that $H$ is even. Only $N(w)$ can contribute to $H$ modulo $2$, so $w$ is also even.

\newpage
\lead{Odd $u$.}Let $m$ be the number of indices $i$ for which $a_i,b_i$ are both odd. Since $q$ is even, $m$ is either 0 or 2. In $S$, a pair with at least one even entry contributes $0$ modulo $4$. Indeed, if just one entry is even, so is $u+a_i+b_i$. For two odd entries $x,y$ their squares and $u^2$ are $1$ modulo $4$, so
\oddterm
It follows that $S\equiv-um\equiv m\pmod4$. The correction $2H$ cancels this dependence on $m$.

Return to $\F_2$. Now $\alpha=w_1w_2$ and $\beta=w_3$. Expanding $N(w)$ shows that
\[
 N(w)+1+w_1+w_2+w_3+w_1w_3+w_2w_3=1+\alpha+\alpha\beta .
\]
Adding $N(a)+w_3 A(a)=\alpha+\alpha\beta+\beta a_1a_2a_3$ gives
\carry
The terms following $1$ sum to $m/2$ modulo $2$, where $m/2$ is formed in the integers. To see this, count the ones in the residue of $a$.

\textbf{At most one.} All four terms vanish and $m$ is zero.

\textbf{Two.} The two positions are $i,i+1$ in cyclic order. Since $q=0$ in $\F_2$, the corresponding entries of $b$ agree. The only surviving summand can be $b_i$, precisely the residue of $m/2$.

\textbf{Three.} The cyclic sum is $q=0$ in $\F_2$. The last term equals $\beta$, which is $1$ exactly when $b$ is nonzero, or equivalently when $m=2$.

As $z$ is even, these identities give the contradiction
\contradictiondisplay
Thus $u$ must be even, so the first thirteen coordinates are all even.

\topic{3}{Completion of the proof}
The homogeneous cubics $G_1,G_2,F$ now vanish modulo $8$. Reducing $C_1,C_2$ modulo $4$ forces $N(y_1),N(y_2)$ to be even, so both triples are even and their $N$ values vanish modulo $8$. All three congruences modulo $8$ then give $4N(v_i)\equiv0\pmod8$. Thus each $v_i$ is even.

If a common zero $x\ne0$ existed over $\Q_2$, put $d=\min_{x_j\ne0}v_2(x_j)$ with $v_2(2)=1$. Then $2^{-d}x$ is integral with a unit coordinate. It is still a common zero by homogeneity, since all three forms scale by $2^{-3d}$. Reduction through $\Z_2\to\Z/8\Z$ preserves the equations and takes that unit to an odd residue, which is impossible.\hfill$\square$

\lead{Corollary.}For every $r=3k+s$ with $k\ge1$ and $0\le s<3$, take $k$ disjoint copies of these three forms and $s$ disjoint copies of $N(X)+2N(Y)+4N(Z)$. Each last form forces its triples even successively modulo $2,4,8$. The same scaling argument gives only the trivial zero in $28k+9s=9r+k$ variables, and setting up to $k-1$ coordinates to zero gives examples down to $9r+1$ variables.
\refnote

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. AI agents developed the example, proofs and verification code. The three-form example and the direct-sum corollary were formalized in Lean. The proof of the corollary is in a \href{https://github.com/SatoriYoukai/artin-cubics-counterexample/blob/3883ed407e538b127893b1fac408ab2d1351fae9/supplement/Extension.lean}{separate supplement}. This manuscript is primarily AI-generated. The mathematical argument has not been independently checked by a human. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/artin-cubics-counterexample/tree/3883ed407e538b127893b1fac408ab2d1351fae9}{Public project materials, revision \texttt{3883ed407e}.}\par\endgroup
\end{document}